\documentclass[11pt,a4paper]{article}
\newcommand{\AuthorName}{Haoyu Zeng}
\newcommand{\AuthorAddress}{School of Mathematical Sciences, Capital Normal University, Beijing, China}
\newcommand{\AuthorEmail}{1230509007@cnu.edu.cn}
\newcommand{\kzurl}{https://github.com/ZiconMiyonowiki/model-theory-lean-KZ-SPOK}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=23pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,tabularx,array,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{163E55}
\definecolor{quiet}{HTML}{49606C}
\definecolor{ruleink}{HTML}{9BABB4}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={An ultrapower counterexample to the Schanuel property over the kernel},
pdfauthor={\AuthorName},
pdfsubject={Unbounded negative predimension and ordinary saturation},
pdfkeywords={exponential fields, Schanuel property, kernel, ultraproducts, first-order definability, Lean}}
\renewcommand{\headrulewidth}{0.45pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{ruleink}\leaders\hrule height\headrulewidth\hfill}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.6em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .4ex}{1.0ex}
\newtheoremstyle{notehead}{7pt}{5pt}{\itshape}{}{\color{ink}\bfseries}{.}{.5em}{}
\theoremstyle{notehead}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{\color{ink}#1.}\enspace\ignorespaces}
\newcommand{\code}[1]{\leavevmode{\small\color{ink}\ttfamily\detokenize{#1}}}
\newcommand{\leanfile}[1]{\href{\kzurl/blob/main/#1}{\code{#1}}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\Lang}{\mathcal{L}_{\exp}}
\newcommand{\td}{\operatorname{trdeg}}
\newcommand{\ld}{\operatorname{ldim}_{\Q}}
\newcommand{\Span}{\operatorname{span}_{\Q}}
\newcommand{\atyp}{\mathrm{atyp}}
\newcommand{\gf}{\mathrm{gf}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\KZ}{\cite{KZar}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries An ultrapower counterexample to the\\[4pt]
Schanuel property over the kernel\par}
\vspace{6pt}
{\large\color{quiet}Unbounded negative predimension and ordinary saturation\par}
\vspace{8pt}
{\normalsize\AuthorName\par}
{\small\color{quiet}\AuthorAddress\par}
{\small\texttt{\AuthorEmail}\par}
\end{center}

\begin{quotation}
\small\noindent\textbf{Abstract.}
We consider the Schanuel property over the kernel (SPOK) using the linear
dimension over the standard rationals in Kirby and Zilber's axiom \(3'\).
In every \(\aleph_0\)-saturated ELA-field there are fixed elements \(a,r\) such that
\(\Delta_F(a,ra,\ldots,r^da)\leq -d\) for every \(d\geq 1\).
A partial type over two parameters suffices. In any nonprincipal ultrapower
of an ELA-field over \(\N\), the class of the sequence \(m\mapsto m\) serves
as \(r\). In particular, the usual complex exponential field has an ultrapower
in which SPOK fails. Together with the existence of pseudo-exponential fields
with standard kernel, this shows that SPOK is not first-order axiomatisable
among ELA-fields.
\end{quotation}

\section{The two roles of the kernel}\label{sec:roles}
An ELA-field is an algebraically closed field \(F\) of characteristic zero equipped
with a surjective homomorphism \(\exp\colon(F,+)\to(F^\times,\cdot)\). Put
\[
 K=\ker\exp,\qquad L=\Q(K),\qquad B=\Span K,\qquad
 \pi\colon F\longrightarrow F/B .
\]
For a finite tuple \(x=(x_i)_{i<n}\), write \(\exp x=(\exp x_i)_{i<n}\). We use
\begin{equation}\label{eq:delta}
 \Delta_F(x)=\td_L L(x,\exp x)-\underbrace{\dim_{\Q}\Span\{\pi(x_i):i<n\}}_{\ld(x/K)} .
\end{equation}
The second term is the dimension of \((B+\Span\{x_i:i<n\})/B\) over \(\Q\).
Axiom \(3'\) requires \(\Delta_F(x)\geq 0\) for every finite tuple.
The field \(L\) contains ratios of kernel elements. The linear dimension uses
only standard rational coefficients.

\topic{Text of the axiom}
We follow the explicit definitions in \cite[\S\S\,1.2, 2.2]{KZar}.
The indexed text bearing the pagination of \cite{KZ} gives the same
definitions.\footnote{The journal page references are taken from indexed text bearing the journal's running heads and pagination. Its link resolves to arXiv. We have not independently verified the publisher's PDF.}
\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}lcc>{\raggedright\arraybackslash}X@{}}
\toprule
Passage & Journal & arXiv v2 & Convention\\
\midrule
\S\,1.2, axiom \(3'\) & p.~1682 & p.~3 & Field extension and quotient of \(\Q\)-vector spaces\\
\S\,2.2 & p.~1684 & p.~5 & Predimension again uses \(\ld\)\\
\bottomrule
\end{tabularx}
\end{center}
In the proof of Proposition~2.3 in \KZ, the authors use a larger scalar field
for an intermediate estimate. They return to \(\Q\) to compute the predimension.

\begin{theorem}\label{thm:main}
Let \(F\) be a field of characteristic zero equipped with a surjective
homomorphism \(\exp\colon(F,+)\to(F^\times,\cdot)\) (in particular, any
ELA-field). Suppose that \(F\) is \(\aleph_0\)-saturated in the ordinary
first-order sense in \(\Lang=\{0,1,+,-,\cdot,\exp\}\).
There exist \(a\in F\) and \(r\in L\) with \(\exp a=2\) such that, for every
\(d\geq 0\), the tuple \(x_d=(a,ra,\ldots,r^da)\) satisfies
\begin{equation}\label{eq:main}
 L(x_d,\exp x_d)=L(a),\qquad \ld(x_d/K)=d+1,\qquad
 \boxed{\Delta_F(x_d)\leq -d}.
\end{equation}
\end{theorem}
\noindent In particular, the pair \((a,ra)\) already violates axiom \(3'\).

\section{Realising a partial type over two parameters}\label{sec:type}

Choose \(a,b\in F\) with \(\exp a=2\) and \(\exp b=-1\), and set \(\tau=2b\).
Surjectivity gives both choices. Since \(\exp b=-1\ne 1=\exp 0\), we have
\(b\ne0\). Thus \(\tau\ne0\) in characteristic zero and
\(\exp\tau=(\exp b)^2=1\).
The argument below uses only the characteristic-zero assumption, the
homomorphism property and the conditions \(\tau\in K\setminus\{0\}\) and \(\exp a=2\).
In particular, algebraic closedness is unnecessary.

\topic{The partial type}
With parameters \(\tau,a\), impose the following conditions on a single
variable \(r\). We take \(\N=\{0,1,2,\ldots\}\).
\begin{align}
 \exp(\tau r)&=1, \label{eq:r}\\
 \exp\bigl(\tau\exp(r^j a)\bigr)&=1 &&(j\in\N), \label{eq:power}\\
 \exp\bigl(P(r)a\bigr)&\ne1 &&(0\ne P\in\Z[T]). \label{eq:avoid}
\end{align}
For each fixed \(j\) or \(P\) this is a formula of \(\Lang\).
Powers are finite products, and integer coefficients are terms built from
\(0,1,+,-\). The indices are external to the structure.
No definition of the standard integers in \(F\) is needed.

\begin{lemma}\label{lem:finite}
Every finite subset of \eqref{eq:r}--\eqref{eq:avoid} holds at every
sufficiently large positive integer \(m\).
\end{lemma}
\begin{proof}
Identify each integer with its image in the prime field of \(F\). For every
positive integer \(m\) and every \(j\in\N\),
\[
 m\tau\in K,\qquad \exp(m^j a)=2^{m^j},\qquad 2^{m^j}\tau\in K,
\]
since \(2^{m^j}\) is a positive integer. This gives \eqref{eq:r} and
\eqref{eq:power}. Each of the finitely many nonzero polynomials in the chosen
conditions has only finitely many integer roots. Outside their union,
\[
 \exp(P(m)a)=2^{P(m)}\ne 1
\]
for every polynomial on the list, since \(2\) has infinite multiplicative
order in characteristic zero. Negative exponents here denote inverses.
\end{proof}

\begin{lemma}\label{lem:compute}
If \(r\) satisfies \eqref{eq:r}--\eqref{eq:avoid}, then \(r\in L\) and
\eqref{eq:main} holds for every \(d\geq0\).
\end{lemma}
\begin{proof}
By \eqref{eq:r} and \eqref{eq:power}, both fractions below have numerators in \(K\) and a common
denominator in \(K\setminus\{0\}\):
\[
 r=\frac{\tau r}{\tau}\in L,\qquad
 \exp(r^j a)=\frac{\tau\exp(r^j a)}{\tau}\in L .
\]
Every entry of \(x_d\) lies in \(L(a)\), and its first entry is \(a\).
Thus \(L(x_d,\exp x_d)=L(a)\) and the transcendence degree is at most one.
The argument uses no interpretation of \(2^r\) for nonstandard \(r\).

Suppose that \(\sum_{j=0}^d q_j r^j a\in B\), where the \(q_j\in\Q\)
are not all zero. Choose a positive integer \(N\) clearing their denominators.
Then
\[
 P(T)=\sum_{j=0}^d(Nq_j)T^j\in\Z[T]\setminus\{0\},\qquad P(r)a\in B .
\]
Write \(P(r)a\) as a finite rational linear combination of elements of \(K\).
Clearing the denominators of this combination gives a positive integer \(M\)
with \(MP(r)a\in K\). This contradicts \eqref{eq:avoid} for the nonzero
polynomial \(MP\). Hence the \(d+1\) images in \(F/B\) are linearly independent
over \(\Q\), giving \(\Delta_F(x_d)\leq1-(d+1)=-d\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:finite} gives finite satisfiability over the two parameters.
Ordinary \(\aleph_0\)-saturation gives a realisation \(r\).
Apply Lemma~\ref{lem:compute} to this same \(r\) for all \(d\).
\end{proof}

\section{Ultrapowers and first-order axiomatisability}\label{sec:up}

\begin{theorem}\label{thm:up}
Let \(F_0\) be any ELA-field, let \(\U\) be a nonprincipal ultrafilter on
\(\N\), and put \(F=F_0^{\N}/\U\). Choose \(a,\tau\in F_0\) as in
Section~\ref{sec:type} and identify each \(c\in F_0\) with its constant class
\([c]_\U\). Set
\[
 r=[\,m\mapsto m\,]_\U .
\]
Then \(F\) is an ELA-field elementarily equivalent to \(F_0\), and
\eqref{eq:main} holds in \(F\) for these \(a,r\). All kernels and dimensions
in \eqref{eq:main} are computed in \(F\).
\end{theorem}
\begin{proof}
The exponential map is defined coordinatewise. By {\L}o\'s's theorem,
\(F\equiv F_0\) in \(\Lang\). In particular, characteristic zero, algebraic
closedness and surjectivity of the exponential homomorphism are preserved.

By Lemma~\ref{lem:finite} each individual formula in
\eqref{eq:r}--\eqref{eq:avoid} holds on a cofinite set, hence on a member of
\(\U\). In particular,
\begin{align*}
 \exp(r^j a)&=[\,m\mapsto 2^{m^j}\,]_\U &&(j\in\N),\\
 \exp(P(r)a)&=[\,m\mapsto 2^{P(m)}\,]_\U\ne1 &&(0\ne P\in\Z[T]).
\end{align*}
Lemma~\ref{lem:compute} now applies. We use each cofinite set separately.
There is no need to intersect countably many members of \(\U\) or to assume
that the ultrapower is saturated.
\end{proof}

\topic{The complex exponential field}
Take \(F_0=\C_{\exp}=(\C,+,\cdot,\exp)\) with the usual exponential map,
\(a=[\log 2]_\U\) and \(\tau=[2\pi i]_\U\).
The first two coordinates and their exponentials are
\begin{align*}
 (a,ra)&=\bigl([\log 2]_\U,[\,m\mapsto m\log 2\,]_\U\bigr),\\
 (\exp a,\exp(ra))&=\bigl(2,[\,m\mapsto 2^m\,]_\U\bigr).
\end{align*}
This pair has predimension at most \(-1\). In each factor the additive
coordinates satisfy an integer relation. No fixed nonzero standard integer
pair witnesses such a relation in the ultrapower. This calculation concerns the
ultrapower and gives no conclusion about Schanuel's conjecture for \(\C_{\exp}\).

\begin{corollary}\label{cor:fo}
If some ELA-field satisfies SPOK, no set of first-order \(\Lang\)-sentences
axiomatises SPOK among ELA-fields. In particular, the conclusion follows
from the existence of an ELA-field with standard kernel satisfying the
ordinary Schanuel property.
\end{corollary}
\begin{proof}
Any such set of sentences true in the given model would remain true in
its ultrapower, contradicting Theorem~\ref{thm:up}.

For the second assertion, suppose \(K_0=\tau\Z\) with \(\tau\ne0\), and put
\(L_0=\Q(\tau)\), \(B_0=\Q\tau\). Apply the ordinary Schanuel inequality to
\((\tau,x)\). Since \(\exp\tau=1\), we obtain
\begin{align*}
 1+\ld(x/K_0)
  &=\dim_\Q\Span\bigl(\{\tau\}\cup\{x_i:i<n\}\bigr)\\
  &\leq\td_\Q\Q(\tau,x,\exp x)\\
  &\leq 1+\td_{L_0}L_0(x,\exp x).
\end{align*}
The last step uses \(\td_\Q L_0\leq1\). Cancelling \(1\) gives SPOK.
\end{proof}

\topic{Existence}
Zilber introduced pseudo-exponential fields in \cite{Zil}. For the precise
existence result needed here, see Bays and Kirby \cite[Theorem~9.1]{BK}.
It supplies an ELA-field with standard kernel satisfying the ordinary
Schanuel property. Thus the hypothesis of Corollary~\ref{cor:fo} is met
independently of Schanuel's conjecture for \(\C_{\exp}\).

\section{Why standard integer relations do not transfer uniformly}\label{sec:uniform}

\begin{proposition}\label{prop:uniform}
Retain the notation of Theorem~\ref{thm:up}. For an exponential field \(D\) define
\begin{equation}\label{eq:rel}
 R_D(a,z)\quad\Longleftrightarrow\quad
 \exists (p,q)\in\Z^2\setminus\{(0,0)\}\quad
 \exp_D\bigl((p+qz)a\bigr)=1 ,
\end{equation}
where \(\Z\) denotes the standard integers, with the quantifier taken
externally. There is no single \(\Lang\)-formula \(\varphi(\tau,a,z)\)
whose truth value agrees with \(R_{F_0}(a,m)\) at every standard
\(m\in\N\) and with \(R_F(a,r)\) at \(r=[\,m\mapsto m\,]_\U\).
\end{proposition}

\begin{proof}
In the \(m\)-th factor take \((p,q)=(-m,1)\). Thus \(R_{F_0}(a,m)\)
holds for every \(m\). Any such formula would give
\(F\models\varphi(\tau,a,r)\) by {\L}o\'s's theorem.
But for each fixed nonzero pair the polynomial \(p+qT\) is nonzero, so
\eqref{eq:avoid} rules out that relation in \(F\). Hence \(R_F(a,r)\) fails.
\end{proof}

\topic{A single algebraic family}
To see the connection with \cite[\S\S\,2.3--2.5]{KZar}, consider the
following family in \(\G_a^2\times\G_m^2\), defined over \(\Q\).
For kernel parameters \(t,u,v\) with \(tv\ne0\), let
\[
 V_{t,u,v}=\{(x_1,x_2,y_1,y_2):\ t x_2=u x_1,\quad y_1=2,\quad t y_2=v\}.
\]
Each member is an affine line. Its image under the multiplicative projection
\(\pr\) is the singleton \(\{(2,v/t)\}\). The unique nonempty projection
fibre has dimension \(1=\dim V_{t,u,v}-\dim\pr(V_{t,u,v})\). Thus
\(V_{t,u,v}^{\gf}=V_{t,u,v}\) in the notation of \cite[\S\,2.4]{KZar}.

Set \((t,u,v)=(\tau,\tau z,\tau\exp(za))\).
For \(z=m\) in the factors and \(z=r\) in the ultrapower all three parameters
lie in the respective kernels, and the graph point
\((a,za,2,\exp(za))\) lies on \(V_{t,u,v}\). Its multiplicative projection
satisfies a nontrivial character relation precisely when \eqref{eq:rel}
holds, since
\[
 2^p\exp(za)^q=\exp\bigl((p+qz)a\bigr).
\]
For standard \(m\) this relation is equivalent to \(p+mq=0\). For \(m\geq1\),
the least value of \(\max\{|p|,|q|\}\) among nonzero solutions is exactly
\(m\). No bound works for the whole family.

\topic{Atypical intersections}
For a singleton \(W=\{w\}\subseteq\G_m^2\), its atypical locus is nonempty
exactly when \(w\) belongs to a proper algebraic subgroup \(H\subsetneq\G_m^2\).
Indeed, for any such \(H\) containing \(w\),
\[
 \dim(W\cap H)=0>\dim W+\dim H-2 .
\]
By the character description of algebraic subgroups of a torus, membership
in some proper algebraic subgroup is equivalent to a nontrivial integer
character relation. A formula testing atypicality uniformly on the projected
singletons would therefore yield the formula excluded by
Proposition~\ref{prop:uniform} upon substitution of the displayed parameters.
In the scheme of \cite[\S\,2.5]{KZar}, the first two disjuncts are false
at our graph points, since \(\dim V_{t,u,v}=1<2\) and \(V_{t,u,v}^{\gf}=V_{t,u,v}\).

\topic{Uniformity in the parameters}
For fixed \(W\) over \(\Q\), the bounded-depth formulation of the
Conjecture on Intersections with Tori (CIT) in \cite[\S\,2.3]{KZar}
allows the bound to depend on \(W\). Each \(W_m=\{(2,2^m)\}\) admits
such a bound. The point \((2,[\,m\mapsto 2^m\,]_\U)\) in the ultrapower
has transcendental second coordinate, since every nonzero polynomial over
\(\Q\) vanishes at only finitely many of the distinct \(2^m\).
We use the same dimension test for these parameter fibres.
The step at issue is the passage from individual bounds to a single formula
for all fibres.

\topic{Changing the scalar field}
Write \(Z(D)=\{z\in D:z\ker(\exp_D)\subseteq\ker(\exp_D)\}\), a subring
of \(D\) containing \(\Z\). In the ultrapower, \(r\in Z(F)\) since every
standard integer preserves the kernel in its factor. Thus over
\(k=\operatorname{Frac}Z(F)\) all entries of \(x_d\) lie in \(k a\).
If one takes the linear dimension over \(k\) modulo the \(k\)-span of the
kernel, our independence argument no longer applies. We draw no conclusion
about that modified axiom.

\section{Scope of the argument}\label{sec:scope}

\topic{A qualification about CIT}
Conjecture~1.2 in \KZ{} describes the atypical locus as a proper subset.
Read literally for arbitrary \(W\), this needs a qualification. If \(W\)
lies in a proper subgroup then \(W\) itself can be atypical, as
\(W_m^{\atyp}=W_m\) illustrates. Our example does not refute the
bounded-depth statement for a fixed variety in \cite[\S\,2.3]{KZar}.

\topic{Ordinary saturation and saturation over the kernel}
Proposition~2.3 of \KZ{} rules out ordinary \(\aleph_0\)-saturated models of
\(\mathbf{ECF}\) under the hypothesis that CIT fails.
For \eqref{eq:delta}, Theorem~\ref{thm:main} needs no such hypothesis.
By Definition~4.2 of \KZ, \(\lambda\)-saturation over the kernel
requires \(\operatorname{etd}(F)\geq\lambda\) and \(F\models\lambda\text{-SEAC}\).
Realising our type may enlarge the kernel by elements such as
\(\tau r\). The argument does not exclude models saturated over their kernel.

\topic{First-order expressibility}
Proposition~5.2 of \KZ{} asserts first-order expressibility under CIT.
Corollary~\ref{cor:fo} rules out a first-order axiomatisation of \(3'\)
among ELA-fields with the reading in \eqref{eq:delta}. The proof of
Theorem~5.7 in \KZ{} compares the ordinary \(\aleph_0\)-saturated models of
two axiom systems and then invokes first-order axiomatisability. Under
\eqref{eq:delta} both classes of saturated models are empty. That comparison
alone therefore yields no equivalence for arbitrary models. We make no
claim about the implication from exponential-algebraic closedness (EAC)
to strong exponential-algebraic closedness (SEAC) for \(\C_{\exp}\).

\section{Formalisation and verification}\label{sec:lean}
A companion Lean~4 formalisation (Lean~4.36.0 and Mathlib) is available at
\href{\kzurl}{\nolinkurl{github.com/ZiconMiyonowiki/model-theory-lean-KZ-SPOK}}~\cite{KZLean}.
In \leanfile{KZ.lean}, saturation quantifies over finite parameter tuples and
families of one-variable formulas in Mathlib's \code{FirstOrder.Language}.
The file proves finiteness of the transcendence degree and computes the
predimension in \(\Z\). It also checks that the pointwise operations agree with
Mathlib's ultraproduct interpretation.

\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Result & Main declarations in the namespace \code{KZ}\\
\midrule
Formulas and finite satisfiability & \code{formula_rep}, \code{eventual_test}\\
Field and dimension calculations & \code{graph_eq}, \code{independent}, \code{compute}\\
Ordinary saturation & \code{saturated_bound}, \code{saturated_not_SPOK}\\
Ultrapowers and \(\C_{\exp}\) & \code{ultrapower_bound}, \code{complex_example}, \code{complex_deficit}, \code{complex_unbounded}\\
Elementarity and standard kernels & \code{elementary_countermodel}, \code{no_axiomatization}, \code{standard_SC_SPOK}, \code{standard_SC_non_elementary}\\
Characters and kernel multipliers & \code{no_uniform_formula}, \code{index_multiplier}\\
\bottomrule
\end{tabularx}
\end{center}
The formal proofs cover Theorems~\ref{thm:main} and~\ref{thm:up}, both conditional
assertions of Corollary~\ref{cor:fo}, and Proposition~\ref{prop:uniform},
without \code{sorry} or extra axioms.
The existence theorem in \cite{BK} is external. The geometric interpretation
and the discussion of \KZ{} are given on paper. The files \leanfile{Audit.lean}
and \leanfile{Replay.lean} respectively report axiom dependencies and replay the
declarations in the imported environment.

\end{document}